\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,tikz,array}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \pdftrailerid{} \fi
\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={Deciding Hadamard grade},pdfsubject={Hadamard factorization of power series},pdfkeywords={Hadamard grade, rational diagonals, algebraic power series}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\C}{\mathbb C}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\hg}{\operatorname{hg}}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\supp}{\operatorname{supp}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\OO}{\mathcal O}

\title{Deciding Hadamard grade}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Rivoal and Roques obtained a lower bound for the Hadamard grade of hypergeometric series assuming the Rohrlich--Lang conjecture. For sequences whose consecutive ratio has rational parameters we give an unconditional algorithm that computes the exact grade, including infinity. The grade is the least number of algebraic series whose coefficientwise product is the given series.

Even for a rational ratio, the factors may acquire rational ratios only on arithmetic progressions of unknown step. A Fourier argument bounds that step despite cancellations between factors. A pole test recovers the integer shifts invisible to the Beukers--Heckman interlacing criterion. We give a complete catalogue for reduced globally bounded hypergeometric series of order at most four and denominator at most fourteen.

For specified solutions of homogeneous recurrences of order at most two with algebraic data, we reduce the remaining factorization tests to the algebraicity algorithm of Bostan, Salvy and Singer. In higher rank, under the assumption that no proper nonempty projective subvariety is periodic, we decide whether the grade is infinite or equals the forward pole order at the integer class.
\end{abstract}


\section{Introduction}
If a series is presented as the coefficientwise product of three algebraic functions, we have an upper bound on its Hadamard grade. What information would certify that a shorter expression is impossible? More basically, what would certify that there is no expression of any length? A recurrence specifies the coefficients without proposing factors. We take this as the input to a decision problem.

For $f=\sum c_nz^n$, its Hadamard grade $\hg(f)$ is the least positive integer $k$ such that
\[
             c_n=\prod_{i=1}^k y_{i,n},\qquad
             \sum_{n\ge0} y_{i,n}z^n\ \text{algebraic over }\C(z).
\]
If no such $k$ exists the answer is $\infty$. This is the invariant of Allouche and Mend\`es France \cite{amf}. Deciding the grade means returning this exact answer after finitely many operations. No candidate list of factors, bound on their degrees or bound on the progression length is supplied.

For a hypergeometric series with rational parameters the height counts integral lower parameters, including the factorial, minus integral upper parameters. Rivoal and Roques \cite[Theorem 2 and Proposition 1]{rr} bounded the grade from below by the absolute height under Rohrlich--Lang and gave a conditional infinite-grade example. Harder and Kramer-Miller \cite[Corollary 3.4]{hkm} obtained exact grades for a family with repeated upper parameter $1/2$. The two height-two examples treated in \cite{hexagon:2612.06647v1} show why counting integer parameters alone cannot decide finiteness. Our first theorem gives a terminating test for the whole rational-parameter class.

\begin{mainthm}\label{mainB}
For an eventually nonzero sequence with successive ratio $\lambda\prod_a(n+a)^{e(a)}$, where $\lambda\ne0$ and the finitely supported integer multiplicities $e(a)$ have rational parameters $a$, the Hadamard grade is computable.
\end{mainthm}
The input here is the list of parameters and multiplicities. A nonzero scale and a geometric multiplier do not affect the answer. The interlacing test of Beukers and Heckman \cite[Theorem 4.8]{bh} concerns finite monodromy for reduced data. F\"urnsinn and Yurkevich \cite[Theorem 3.5]{fy} treat algebraicity with arbitrary parameters. A factorization poses a further problem. Parameters absent from the input can occur with opposite signs in two factors. Moreover the reciprocal theorem of van der Put and Singer \cite{vps,pz} produces progressions without a usable step bound for this search.

\begin{mainthm}\label{mainH}
Given a nonzero homogeneous scalar recurrence of order at most two with coefficients in $\overline{\Q}(n)$, and algebraic initial data specifying its solution on a nonsingular tail, the Hadamard grade over $\C$ is computable, including the value $\infty$.
\end{mainthm}

The input consists of rational functions given exactly over a number field and initial values given as algebraic numbers. The factors are allowed arbitrary complex coefficients. In particular the field of the input is not imposed as a field of definition for the factors. The algorithm of Bostan, Salvy and Singer \cite[arXiv version, Theorem 7 and Algorithm 1]{bss} tests algebraicity of a specified D-finite series with rational data. We use it after reducing a family of possible polynomial multipliers to a single test and passing to rational coordinates.

Singer's algorithm \cite{sing} concerns algebraic solutions of a linear differential equation. A specified germ can be algebraic even when the full solution space contains transcendental functions. We need a decision for the particular germ selected by the initial data. Section~\ref{s15.1} explains how to reach that question without enumerating polynomial multipliers of unbounded degree.

For the next statement let $K=\C(n)$, $\sigma n=n+1$ and $X_{n+1}=M(n)X_n$. Write $M_j(n)=M(n+j-1)\cdots M(n)$. For a fixed extension of $\sigma$ to $\overline K$, a periodic projective subvariety satisfies $\sigma^j Z=M_j Z$ for some $j>0$. Let $p_0$ be the negative of the minimum order at $n=0$ of the nonzero entries of the transfer from $X_{n-L}$ to $X_{n+L}$ for all sufficiently large $L$.
\begin{mainthm}\label{mainI}
Suppose an invertible rank-$r$ system over $\overline{\Q}(n)$, $r\ge2$, has no periodic proper nonempty projective subvariety. For any nonzero algebraic initial state on a nonsingular tail and any nonzero rational linear observation over $\overline{\Q}(n)$ the Hadamard grade belongs to
\[
                         \{p_0,\infty\}.
\]
There is a uniform algorithm to decide between them on this class. If $p_0<1$ the grade is infinite.
\end{mainthm}

This is an algorithm on a specified class. The projective hypothesis is an assumption on the system. Testing that assumption in full generality is outside the assertion.

\subsection{Where the finiteness comes from}
In Section~\ref{ratio} the denominator of a projected jump and the period of a row are bounded separately. This suffices to decide grade without settling whether the first block alone can always be used. Sections~\ref{descent} and \ref{catalogue} distinguish exact descent results from finite computations. Sections~\ref{directions}--\ref{split} address a different source of unboundedness. After the scalar rows have been chosen, the residual sequence can still require further sectioning. Ratios of singular points bound how much of this extra step can matter.

\section{Hypergeometric-type sequences}\label{ratio}

\subsection{From coefficients to a circle}\label{s1}
We use the circle notation of \cite[\S2]{hexagon:2612.06647v1}. A finite change in the target can be made in a factorization by setting one factor to the prescribed value and the others to one at each changed index. Each series then changes by a polynomial. To extract a section, apply the root-of-unity filter for its residue $r$, remove $z^r$ and replace $z^m$ by $z$. All three operations preserve algebraicity. In the opposite direction, interleave the factors separately, padding shorter products by the series $1/(1-z)$.

Write the ratio of the eventually nonzero sequence $c_n$ as
\[
 \frac{c_{n+1}}{c_n}=\lambda\prod_a(n+a)^{e(a)},\qquad
 \lambda\ne0,\quad e(a)\in\Z
 \tag{1}\label{e1}
\]
with $e$ finitely supported on $\Q$. The unknown factors can have complex parameters. For a rational ratio the degree excess $\sum_a e(a)$ must vanish if the series is algebraic. A positive excess forces zero radius of convergence. A negative one makes the series entire, and an entire algebraic function has polynomial growth and is a polynomial, contrary to eventual nonvanishing.

\step{Signed data.} Combine parameters that differ by integers. The resulting function on $\T=\Q/\Z$ and its height are
\[
                  v(x)=\sum_{a\equiv x}e(a),\qquad h=-v(0).
\]
To test a nonzero finitely supported row $w$, first require $w(0)=-1$. Choose a grid of denominator $D$ containing its support. For every unit $u$ modulo $D$, read the entries in order of increasing fractional part of $ux$. Call $w$ admissible if deleting zeros always leaves a concatenation of pairs $(-1,+1)$. The test is unchanged on a finer grid because reduction of units modulo a divisor is onto by the Chinese remainder theorem.

\begin{theorem}[Circle criterion for reduced data]
Suppose the parameters in \eqref{e1} lie in $(0,1]$, $\sum e=0$ and $v\ne0$. Finite grade is equivalent to $h>0$ and, for some $m\ge1$, a decomposition into admissible functions
\[
                  v(mx)=w_1(x)+\cdots+w_h(x)\qquad(x\in\T).
 \tag{2}\label{e2}
\]
The finite grade is then exactly $h$. The necessity of \eqref{e2} holds for arbitrary shifts.
\end{theorem}

\begin{proof}
Take a common step $m$ on which all factors have rational ratios, as justified in \S\ref{s4.1}. On the section of multiples of $m$ the degree excess of the target is $m\sum_a e(a)$. This must be zero by the balance test on the factors. Grouping the $m$ consecutive terms of the ratio replaces $a$ by the list $(a+j)/m$ for $0\le j<m$. On the circle this pulls back $v$ by multiplication by $m$. Lemma~\ref{red} makes every nonempty factor row admissible, so evaluation at zero counts exactly $h$ such rows. This proves necessity, including for parameters outside the chosen interval.

Conversely take a positive sign at $x$ as an upper parameter and a negative sign as a lower one, using the representatives in $(0,1]$. Their Pochhammer quotient is algebraic by \S\ref{s4.1}. Products cancel exactly. For $mn+r$ the classes are unchanged, and integer shifts of actual parameters must be tracked. The short argument in \S\ref{s5.2} does this, including for reduced inputs. Interleave and absorb any geometric scale into one factor.\end{proof}

\subsection{Two inputs and the transfer to reduced data}\label{s4.1}
The reduction below is proved in \cite[\S3]{hexagon:2612.06647v1}. We record the precise inputs because the algorithm must retain a rational multiplier discarded by the circle test.

\step{Reciprocal theorem.} Work with tails and write $K=\C(n)$. Recurrence means finite-dimensional shift span over $K$. The reciprocal theorem of van der Put and Singer \cite{vps,pz} gives rational successive ratios on a finite set of progressions whenever an eventually nonzero sequence and its reciprocal are both recurrent. For a product $c=\prod_i y_i$ with ratio \eqref{e1}, the reciprocal of $y_i$ is the product of $1/c$ and the remaining factors. All are recurrent, since algebraic series are D-finite and products of shift bases span the shifts of a product. We may refine to a common step by multiplying successive ratios.

\step{Reduced quotient.} Remove the geometric scale and choose representatives with real parts in $(0,1]$. Shifting the parameters into this strip and cancelling common terms writes a balanced tail as
\[
 R(n)b_n,\qquad b_n=\frac{\prod_{a\in U}(a)_n}{\prod_{b\in V}(b)_n},
 \qquad R\in K^\times .\tag{3}\label{e5}
\]
Here $U,V$ are disjoint modulo integers and have equal size $s$. Set $b=\sum b_nz^n$ and $\theta=z\,d/dz$.

\begin{lemma}[Reduction to interlacing, {\cite[\S3]{hexagon:2612.06647v1}}]\label{red}
If $s>0$ and the series in \eqref{e5} is algebraic, the reduced parameters are rational and their signed row is admissible. For every admissible row the canonical series $b$ is algebraic.
\end{lemma}

We recall the part of the proof used below. For admissible data the lower list contains $1$, so the recurrence gives a homogeneous equation
\[
 \left(\prod_{a\in V}(\theta+a-1)-z\prod_{a\in U}(\theta+a)\right)b=0 .
\]
By Beukers and Heckman \cite[\S3 and Theorem 4.8]{bh} its solution space $W$ is irreducible with finite monodromy and a nonidentity reflection at $1$. In rank one the same facts follow from the binomial formula. Thus the branches of $b$ span $W$, and their differences do too, since their span is invariant and nonzero. Every nonzero polynomial in $\theta$ acts injectively on $W$ as a map to its image. Otherwise it kills $W$ by irreducibility, whereas solutions of an Euler equation have trivial continuation around $1$. The converse problem for the full multiplier $R$ requires more than interlacing. Compare the algebraicity criterion of F\"urnsinn and Yurkevich \cite[Theorem 3.5]{fy}.

\subsection{Which rational corrections are possible?}\label{s4.2} \begin{proposition}[Pole test]\label{pole} In \eqref{e5}, for admissible data, the series with coefficients $R(n)b_n$ is algebraic precisely when all poles of $R$ are simple and belong to
\[
   \{-a+j:a\in U,\ j\ge1\}\ \cup\
   \{-b-j:b\in V,\ j\ge0\}.                                           \tag{4}\label{e7}
\]
For $s=0$ the rule says $R$ must be a polynomial. \end{proposition}\begin{proof}
We use shifts to realize the permitted poles. To exclude all others, we lift a map on the space of branches and compare coefficients. For sufficiency, $b_{n-j}/b_n$ has simple poles at $-a+i$ for $1\le i\le j$, and $b_{n+j}/b_n$ at $-b-i$ for $0\le i<j$. There are no cancellations. Multiplying by a polynomial in $n$ isolates any desired simple reciprocal. Shifts, polynomial multiplication via $\theta$, and sums preserve algebraicity.

For necessity when $s=0$, clearing denominators sends the algebraic series to a rational one. Average its branches to a rational solution of that same equation in $\theta$. The difference is killed by a polynomial in $\theta$, hence is a finite sum of fractional powers locally at zero by passing to a finite cover and comparing Laurent coefficients. On a tail $R(n)$ is therefore the coefficient sequence of a rational function and is polynomial by exponential independence.

A common sign cancellation can leave a nontrivial rational multiplier in the coefficients. Formula \eqref{e7} specifies exactly the poles that such a multiplier may have. For the nonempty case, the following argument uses the finite monodromy of the \emph{reduced} quotient.

For $s>0$ write $F=\sum R(n)b_nz^n$ with arbitrary repairs at exceptional indices. Write $R=J/D_0$ with polynomials $J,D_0$. Then $D_0(\theta)F=J(\theta)b+p(z)$ for a polynomial $p$. On the finite-dimensional span of the branches of $F$, the map $D_0(\theta)$ admits a monodromy-equivariant section on its image, by averaging a linear section over the finite permutation group of branches. The image contains $J(\theta)W$, since branch differences of $b$ span $W$ and the polynomial disappears in differences. Here one may remove the union of all exceptional points when taking loops, since extra punctures do not change the old monodromy image.

Composing $J(\theta)$ with this section gives an equivariant map $T$ from $W$ to algebraic functions. Then $F-T(b)$ has polynomial image under $D_0(\theta)$, so is a finite sum of fractional powers locally at zero by the same Laurent argument. Also $T(b)=\sum_{i<s} r_i(z)\theta^i b$ with rational $r_i$. Indeed solve these equations simultaneously on a basis of $W$. Its derivative matrix is invertible at an ordinary nonzero point by uniqueness for the equation, and equivariance makes the algebraic coefficients single-valued, hence rational.

Clear denominators, allowing Laurent polynomials on the right so the multiplier on the left has nonzero constant term. Comparing coefficients on a tail and dividing by $b_n$ gives the rational identity
\[
 \sum_{j=0}^d q_j R(n-j)b_{n-j}/b_n
     =\sum_{j=-e}^e p_j(n)b_{n-j}/b_n,\qquad q_0\ne0 .
\]
On the right all poles satisfy \eqref{e7}. In a class $-a+\Z$ a first pole of $R$ at $-a+i$ with $i\le0$ would therefore be impossible. At a first multiple pole, all earlier poles are simple. In the terms $j>0$ an earlier pole at $i-j\ge1$ requires $j<i$, whereas a pole of the shift quotient requires $j\ge i$. Thus only the $j=0$ term could have a multiple pole. In a class $-b+\Z$ the positive-$j$ quotients have no poles, and have a zero at $-b+i$ for $1\le i\le j$. This rules out a first multiple pole, and at a first forbidden $i\ge1$ every earlier allowed pole is cancelled by this zero. In any other class a first pole is impossible. This proves \eqref{e7}.\end{proof}

\subsection{A finite bound from Fourier analysis}\label{s3.1}
There are two unbounded choices in \eqref{e2}, the denominators of cancelling pairs and the length $m$ of the progression. Here are finite bounds for both. Assume $v\ne0$ and $h>0$. Write $N$ for a denominator of $v$, meaning $\supp v\subseteq\frac1N\Z/\Z$.

\step{First bound.} Every nonzero projected position $y=mx\bmod1$ used by a row has reduced denominator at most $N$. Indeed, write $y=a/d$ in lowest terms and choose a unit carrying $a$ to $1$ modulo $d$. Lift it to a unit at the common denominator of the arrays and $mN$. After this multiplication, $y$ projects to $1/d$. The visible jumps are still on the grid of denominator $N$.

Every block starts immediately after a common minus, with all interior running sums zero. Before the first visible jump there cannot be an invisible cancelling pair. Such a pair would need a row that has already risen, since one row must jump down. Equivalently the individual running sums are nonnegative and their sum is still zero there. If $d>N$, the position $1/d$ would be in this forbidden interval. This proves the bound.

One may thus take $D=\lcm(1,\ldots,N)$. A smaller multiple of $N$ suffices if it includes the denominators of all projected invisible points remaining after the tests of \S\ref{s3.2}. The bound on $d$ concerns the projected position. The actual positions on the lifted circle may have much larger denominators.

\step{Second bound.} It is useful to record the carry in a change of ordering. If $d$ is an inverse unit modulo $Dm$, the position with block $j$ and offset $a/D$ comes from block and numerator
\[
       \big(dj+\lfloor da/D\rfloor\bmod m,\ da\bmod D\big).\tag{5}\label{e3}
\]
This is just multiplication of $(j+a/D)/m$ by $d$ before separating its integral and fractional parts in block coordinates.
 For one factor set $f_a(j)=w((j+a/D)/m)$ for $1\le a<D$ and $j\in\Z/m$. For every $t$ with $1+Dt$ prime to $m$, use $1+Dt$ as the inverse multiplier as in \eqref{e3}. Every point $j/m$ carries a minus in every factor by \eqref{e2} and $v(0)=-h$. Hence each block has net interior sum $1$, so reindexing blocks gives
\[
                   \sum_{a=1}^{D-1} f_a(j+ta)=1 \quad\text{for all }j .          \tag{6}\label{e4}
\]
For a nontrivial $m$-th root $\xi$ of order $q$, sum \eqref{e4} against $\xi^{-j}$. The right side sums to zero. On the left, translating $j$ by $ta$ multiplies the Fourier coefficient by $\xi^{ta}$. Consequently
\[
 P(X)=\sum_{a=1}^{D-1}\left(\sum_j f_a(j)\xi^{-j}\right)X^a
\]
vanishes at every $\xi^t$ so obtained. At least $\varphi(q)$ different roots occur. Indeed modulo each prime dividing $q$, at most one residue of $t$ is forbidden. Restrictions at other primes of $m$ can be met separately. If $\varphi(q)>D-1$, $P$ is zero.

The geometric sum of all $m$-th roots raised to $u$ equals $m$ if $m\mid u$ and vanishes otherwise. Fourier inversion thus gives every $f_a$ period dividing
$M=\lcm\{q:\varphi(q)\le D-1\}$, a finite computable integer since $\varphi(q)^2\ge q/2$ by prime-power factorization. Put $m'=\gcd(m,M)$. The array repeats every $m'$ blocks, including the common minus signs. It is the pullback of its first $m'$ blocks rescaled to the circle. This smaller array still alternates under every unit modulo $Dm'$, since the unit lifts modulo $Dm$ and multiplication commutes with the pullback. Equation \eqref{e2} similarly descends. It suffices to try $m'\mid M$ on the grids of size $Dm'$. These are bounds for decidability, with no efficiency claim.

\subsection{Integer shifts and the exact pole test}\label{s5.1}
For a proposed step $m$ and $x\in\T$ define
\[
             L_m(x)=\max_{c\equiv x}\ \sum_{j\ge0} e(mc-j).
\]
This maximum includes the value zero far to the left. For general input \eqref{e1}, add to \eqref{e2} the condition
\[
       \#\{i:w_i(x)=+1\}\ \ge\ L_m(x)\quad\text{at every position }x.       \tag{7}\label{e8}
\]
It is automatic for representatives in $(0,1]$, as each original class contains just one possible jump and its prefix is either zero or the net value. The proof below explains why the sampling by $m$ in this maximum matters.

\subsection{Constructing the factors}\label{s5.2}
\begin{proof}[Proof of Theorem~\ref{mainB}] We compare the available poles of individual factors with the rational correction of the target, then check that the same test works on every residue. For the original ratio let $b_n$ be its representative quotient \eqref{e5}, possibly with repetitions. At $n=-c$ the rational correction $R(n)$ has order
\[
 v(x)\mathbf 1_{c>0}-\sum_{j\ge0} e(c-j),\qquad c\equiv x.
 \tag{8}\label{e9}
\]
In fact if $r(c)$ denotes this order, the shift quotient $R(n+1)/R(n)$ contributes $r(c-1)-r(c)$ to $e(c)$. Summing from the left gives \eqref{e9}.

Fix an array of admissible functions summing to the target signed data. At class $x$ let $p_x$ and $q_x$ count its plus and minus signs. By \eqref{e7}, at $c\le0$ the available simple poles at $-c$ occur only in the $p_x$ factors with an upper parameter there. At $c>0$ they occur only in the $q_x$ factors with a lower parameter there. At the integer class $p_0=0$. Since $p_x-q_x=v(x)$, both bounds on \eqref{e9} are exactly
$\sum_{j\ge0} e(c-j)\le p_x$. Conversely, if these bounds hold, distribute each pole among distinct available factors at that location. Poles at different locations can be assigned independently by \eqref{e7}. Give the polynomial numerator, geometric multiplier, and constant to one factor. The products of the representative quotients match because opposite signs at the same position cancel. This constructs the product on a tail.

On the progression $mn+r$, $0\le r<m$, each parameter $a$ becomes the list $(a+r+j)/m$, $0\le j<m$. For a fixed $c$, the new prefix sum is exactly
\[
         \sum_{d\ge0}\sum_{j=0}^{m-1}e(mc-r-md-j)
              =\sum_{i\ge0}e(mc-r-i).
\]
At $r=0$ this proves precisely \eqref{e8} by the preceding paragraph. At general $r$ the maximum is $L_m(x-r/m)$. Translate all the functions by $r/m$, using $w_i(x-r/m)$. Every $j/m$ carries a minus in every factor. Translation therefore retains the minus at zero and preserves cyclic alternation under all units. This supplies the needed array for every residue, after which interleaving completes the construction.

The bounds of \S\ref{s3.1} are unchanged. When the array repeats with period $m'\mid m$ in the block index, write $m=m'b$. Its value at $x$ is the smaller array's value at $bx$. For fixed $y$, the maximum of $L_m(x)$ over $bx=y$ is precisely $L_{m'}(y)$, since $bc$ runs over all representatives of $y$. Thus \eqref{e8} descends too. Each test is finite because the prefix in any class changes only finitely often. Check the array support and all preimages of the original parameter classes, taking zero elsewhere.

If $v$ vanishes identically, all factors on the progressions must have zero data by counting at zero. The pole test with no available signs says that the original correction must be polynomial, since any pole survives on a progression. This gives grade one, and otherwise infinite grade. If $v\ne0$ but $h\le0$, counting at zero already rules out a product. This completes Theorem~\ref{mainB}.\end{proof}

\step{A check on sampling.} Take the coefficients $(1/2)_n/((1)_n(n+1/2))$. In the half-integer class the signed multiplicities are $2$ at $1/2$ and $-1$ at $3/2$. At step two, $L_2(1/4)=2$ and $L_2(3/4)=1$. The odd progression reverses the two values. For any $m$, the position $1/(2m)$ requires two plus signs but $h=1$. Thus an innocuous-looking denominator can change grade one to infinity.

\section{Descent to step one}\label{descent}

For reduced parameters we ask whether a witness at any step implies a witness for $m=1$. The two-ordering result has a direct proof by integral flows. The prime projection theorem and its consequences use a finite computation separate from the search in Section~\ref{catalogue}. We call a series with rational coefficients globally bounded when it has positive radius of convergence and, after a nonzero integer rescaling of the variable and clearing a common denominator, has integer coefficients. For the reduced hypergeometric inputs here, Christol's criterion \cite{christol} tests the nonnegativity of all interior prefix sums in every unit ordering.

\subsection{Two orderings and the fixed-denominator test (by hand)}\label{s3.4}
\begin{theorem}[Descent with two orderings]
Suppose $v$ is reduced and supported on the grid of denominator $N$. If the unit orderings of its interior support form at most two orders up to reversal, global boundedness suffices for a decomposition at step one. In particular this holds in every rank when $\varphi(N)\le4$. It also holds for prime $N$ by a separate observation.
\end{theorem}

\begin{proof}
We may assume $v\ne0$. Its interior signed jumps sum to $h$ and every prefix in each ordering lies between $0$ and $h$. This implies $h>0$. Take the two orders, repeating one if necessary. For each prefix $I$ in either, put $s_I=\sum_{a\in I}v(a)$. We seek an integer vector $w$ with
\[
    \left\lfloor s_I/h\right\rfloor\ \le\ \sum_{a\in I}w(a)\
                     \le\ \left\lceil s_I/h\right\rceil .
\]
Such a vector exists by integral network flow. To see the precise network, take two paths on copies of the points in their respective orders. Direct the first path backwards and the second forwards. Join matching points by edges from the first copy to the second, with flow $w(a)$ in $[-1,1]$. Send one unit into the last point of the first order and out of the last point of the second. Conservation identifies the path flows across each cut with the corresponding prefix sums. Give each cut the displayed bounds.
The two copies of each label are connected by a single signed edge. This is why one variable occurs in both prefix systems, as shown in Figure~\ref{network}.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.75cm,y=1cm,font=\small,>=stealth]
\foreach \x/\a/\b in {0/a/c,1/b/a,2/c/d,3/d/b}{
\node[draw,circle,inner sep=2.5pt] (t\a) at (\x,1.8) {$\a$};
\node[draw,circle,inner sep=2.5pt] (b\b) at (\x,0) {$\b$};}
\foreach \a/\b in {d/c,c/b,b/a}{\draw[->] (t\a)--(t\b);}
\foreach \a/\b in {c/a,a/d,d/b}{\draw[->] (b\a)--(b\b);}
\foreach \a in {a,b,c,d}{\draw[->,thick,teal!80!black] (t\a)--(b\a);}
\draw[->] (4,1.8)--(td) node[midway,above] {$1$};
\draw[->] (bb)--(4,0) node[midway,below] {$1$};
\node[left] at (-.26,1.8) {first order};
\node[left] at (-.26,0) {second order};
\end{tikzpicture}
\caption{The two prefix orders on four labels. The top path runs backwards and the bottom path forwards. Each diagonal edge has signed flow $w(a)$ for its own label $a$. Crossings are not vertices.}\label{network}
\end{figure}
 The fractional flows $w=v/h$ are feasible. All capacities and demands are integral. Equivalently, round on cycles of fractional edges until every flow is integral, since no vertex has just one fractional edge.

Thus $w$ has total one and prefix sums in $\{0,1\}$, also in the reverse orders. Add the minus at zero. This is one admissible row. At every prefix the residual $v-w$ has height between zero and $h-1$, since the boundary values $s_I=0,h$ forced $0,1$ respectively. Induction gives the decomposition. For prime $N$, every nonzero point can be made first by a unit. Thus all interior jumps are nonnegative and individual binomial rows suffice.\end{proof}

\step{A decision procedure for each fixed denominator.} There is also a finite test of the universal descent assertion for any \emph{fixed} $N$, simultaneously over all orders. Fix the uniform $D,M$ of \S\ref{s3.1}. On the grid of size $DM$ list every admissible row with the required block minuses. The nonnegative integer multiplicities of these rows must make their sum invariant across blocks and zero off the projected $N$-grid. These are homogeneous integral linear equalities.

The resulting monoid has a computable finite generating set. Intersect the real cone with the coordinate-sum-one simplex. Its rational vertices give integral ray generators after scaling. Subtract the integer parts of a nonnegative real ray expression for a lattice point. The remaining lattice point lies in the bounded sum of the unit ray segments, so can be enumerated. Include it and the ray generators. Each projected generator can be tested at step one on the grid $D$. Addition preserves decomposability. Thus all generators passing is equivalent to descent at that $N$. No uniform conclusion over $N$ is assumed.

\subsection{Prime projection (computer-assisted)}\label{s3.5}
\begin{theorem}[Descent after multiplication]
If \eqref{e2} holds at step $m$, then $mv$ is a sum of $mh$ admissible rows at step one. Thus $v$ belongs to the rational cone generated by step-one rows. If the rows witnessing \eqref{e2} are a union of complete translation lists $(w(x+j/m))_{0\le j<m}$, counting multiplicities, then $v$ itself descends.
\end{theorem}

This result uses the finite hypergeometric classification \cite{bh} and a small positive computation in \S\ref{s3.6}. The decision algorithm is independent of these inputs. The assertion about the cone replaces the unknown step by a necessary condition in linear programming. For any positive multiple of $v$ the first bound in \S\ref{s3.1} gives the same finite grid.

\begin{proof}
We reduce to projection by one prime. The infinite families are handled by identities of polygons, and the remaining images by positive witnesses. For a function on the circle write $[p]_*w(y)=\sum_{px=y}w(x)$. We prove that for $p$ prime, if $w$ is admissible and negative on all of $\mu_p=\{x:px=0\}$, then $[p]_*w$ splits into $p$ admissible rows. Apply this to each row with $p\mid m$. Their new sum is $p\,v((m/p)y)$, so at all remaining block boundaries every row is again negative. Iteration proves the first assertion. A complete list of translates sums to $([m]_*w)(mx)$, so iteration on just one representative per list proves the second.

\step{A telescoping identity.} For $a\ne0$ put $U_a(t)=\operatorname{sgn}(a)\sum_{ax=t}\delta_x$, and $U_0(t)=0$. For integers $b>c$ let
\[
 W(b,c;t)=U_b(t)-U_c(t)-U_{b-c}(0).
\]
This is admissible if $t\ne0$, or if $t=0$ and $b,c$ have the same strict sign. It has a minus at zero and total zero. For $0<t<1$ its interior running sum away from jumps is
\[
       \lfloor by+1-t\rfloor-\lfloor cy+1-t\rfloor-\lfloor(b-c)y\rfloor ,
\]
which is zero or one. For $t=0$ and equal strict signs the same formula with $1-t$ replaced by zero follows by counting the nonzero points. Unit multiplication simply replaces $t$ by its conjugate, so this proves the assertion.

Suppose $p\mid b-c$ and $p\nmid b$. Put $d=(b-c)/p$. If the row is negative on $\mu_p$, then
\[
 [p]_* W(b,c;t)=U_b(pt)-U_c(pt)-pU_d(0)
         =\sum_{j=1}^p W(c+jd,c+(j-1)d;pt).
\]
Each summand is admissible. If $pt=0$ and $b,c$ have opposite signs, the two positive polygons meet $\mu_p$ because both indices are prime to $p$. This contradicts negativity there. Thus when $pt=0$ all the indices used have the same strict sign.

\step{Why the multiplier matters.} The proof gives nonnegative rational weights of sum $h$ for $v$. The remaining question is whether $v$ admits integral weights with that same sum. Section~\ref{s3.7} answers this in height two.

\subsection{Projection witnesses (computer-assisted)}\label{s3.6}
First strip off any common rotational symmetry of the positive and negative lists, as in \cite[Theorem 5.3]{bh}. A rotation of order $q>1$ gives $w(x)=w_0(qx)$ with $w_0$ admissible by lifting units. If $p\mid q$, the image is $p$ copies of $w_0((q/p)y)$. Otherwise multiplication by $q$ permutes $\mu_p$, and $[p]_*$ commutes with this pullback. Induct on rank. Rank one is impossible. In rank two both minuses lie over zero, so each of the two positive points gives one binomial row.

\step{The two unbounded families.} By \cite[Theorem 5.8 and Table 8.3, no.\ 1]{bh}, in the imprimitive case and the symmetric group family the signed row is, up to sign,
\[
      U_{r+s}(\alpha+\beta)-U_r(\alpha)-U_s(\beta),
         \qquad r,s>0,\quad\gcd(r,s)=1 .
\]
This includes cancellation of a common point in the symmetric group case. A scalar shift by $z$ adds $rz,sz$ to $\alpha,\beta$, respectively.

If the single polygon is negative, it contains $\mu_p$, so $\alpha+\beta=0$ and $p\mid r+s$. The row is $W(r,-s;\alpha)$. If one of the two negative polygons contains $\mu_p$, say the first, then $\alpha=0$, $p\mid r$ and the row is $W(r+s,s;\beta)$. Coprimality gives the conditions of \S\ref{s3.5}. Otherwise each negative polygon covers at most one point of $\mu_p$. Hence $p=2$, $r,s$ are odd and after exchange $\alpha=0,\beta=1/2$. With $a=(r+s)/2$ the image equals
\[
        W(a,a-r;1/2)+W(a,a-s;1/2)
\]
since the intermediate terms cancel. This exhausts the families.

\step{Finite check.} By \cite[Proposition 5.7, Theorems 5.14 and 7.1, Tables 8.1--8.3]{bh}, it suffices to include ranks three and four on the grid of denominator $24$ for the primitive groups with imprimitive reflection subgroup. For the remaining exceptional groups, after a common scalar shift the spectra are stable over one of the following fields in the indicated ranks. Enlarging the field only enlarges the search.
\[
\begin{array}{c|cccccc}
 K' &\Q&\Q(\zeta_3)&\Q(i)&\Q(\sqrt5)&\Q(\sqrt{-7})&\Q(\zeta_3,\sqrt5)\\
 \hline
 n&3\text{--}8&3\text{--}6&4&4&3&3
\end{array}
\]
To make the coverage of the table explicit, in Shephard--Todd numbering the rational column includes groups 28 and 35--37. The $\Q(\zeta_3)$ column includes 25, 26 and 32--34. Groups 29 and 31 use $\Q(i)$, group 30 uses $\Q(\sqrt5)$, and group 24 uses $\Q(\sqrt{-7})$. The last column includes 27 and also 23, since it contains $\Q(\sqrt5)$. It is enough to use a field of definition of the matrices because each spectrum is the root set of a characteristic polynomial over that field.

For a primitive $d$-th root, $\varphi(d)\le n[K':\Q]$, so $d\le2(n[K':\Q])^2$. Enumerate unions of Galois orbits of size $n$ in total, then all ordered pairs with strict interlacing under all units. For the fields above, restrict units respectively by no condition, $1\bmod 3$, $1\bmod4$, squares modulo $5$, squares modulo $7$, or both conditions at $3,5$. Each restriction applies only when its modulus divides $d$, by the Chinese remainder theorem.

Translate each lower coset of $\mu_p$ to zero and project. Different choices inside the coset give the same image. Up to units this gives 363 images, including the grid check. The verifier uses 34 direct binomial decompositions, finds 245 on visible positions and 84 with extra positions. It checks every nontrivial witness by addition and interlacing. Only positive witnesses are required.\end{proof}

\subsection{Height two and small spans (computer-assisted)}\label{s3.7}
\begin{theorem}[Descent theorem]
For reduced data of height two, a decomposition at any step implies a decomposition at step one, for every order and denominator. More generally, at any height the same conclusion holds if the projected rows in \S\ref{s3.5} span a space of dimension at most five over $\Q$. The passage to the cone uses the computer-assisted projection result. The argument from the cone is elementary.
\end{theorem}

\begin{proof}
The issue is the passage from rational weights to integer weights. At height two we can subtract a single row, whereas at small span we use the possible partitions of the weights. Work on the common grid of the rows. For any conjugate ordering and any interior prefix let $s(w)$ denote its signed sum, excluding zero. For an integral vector of total zero with value $-1$ at zero, admissibility is exactly the requirement that every $s(w)$ belong to $\{0,1\}$. The prefixes in the identity order determine all interior coordinates by subtraction.

Suppose that $v=\sum_i\lambda_i w_i$ with positive rational weights and admissible rows. This is what \S\ref{s3.5} supplies. At height two, $\sum_i\lambda_i=2$. If $s(v)=0$ or $2$, all the $s(w_i)$ equal $0$ or $1$, respectively. If $s(v)=1$, either value is possible. Hence for \emph{any} chosen row $w_i$ every prefix of $v-w_i$ is zero or one. Its value at zero is $-1$ and its total is zero. Thus it is the second row. This argument allows cancellations at every grid point.

\step{Small spans.} Reduce to linearly independent rows by moving the weights along any dependence until a weight first vanishes. The coefficients in a dependence sum to zero by the coordinate at zero, so they have both signs. Remove all integer parts of the weights as actual rows. Unless nothing remains we have an integral residual $u=\sum_{i=1}^r x_i w_i$ with $0<x_i<1$, distinct rows and $r\le5$. Its height $k=\sum_i x_i$ is a positive integer below $r$.

Height one follows directly from the prefix bounds and integrality. Height two was just proved. The case $k=r-1$ is impossible, since $\sum_i w_i-u$ would be an integral convex combination of distinct binary prefix vectors with every weight $1-x_i$ positive. Integrality would force all those vectors to agree. Only $r=5,k=3$ remains.

In each nonconstant prefix column $(s(w_i))_{i=1}^5$ take the set of indices on the side of weight one, using the weights $x_i$. Both sides have integral weight and each index weighs less than one. Thus the side of weight two has at least three indices, and the side of weight one has exactly two. These pairs intersect. Two disjoint pairs would leave weight one for the last index. Pairwise intersecting edges have a common vertex unless they form a triangle, as is seen by fixing two edges. A triangle would leave two indices outside all pairs, giving identical rows.

Let $i$ be a common vertex. Then $s(u-w_i)$ is zero or two for every prefix, including constant columns. Taking differences along the identity order shows that $(u-w_i)/2$ is integral. It is admissible, giving $u$ as $w_i$ plus two equal rows. Restoring all removed rows completes the proof.\end{proof}

\step{Remaining question.} A failure of integral descent would require height at least three and at least six independent rows in every representation in the cone. Even at height two one cannot simply keep the first block. On the grid of size $24$, put pluses at $1,7,17,23$ and minuses at $0,3,12,21$. This row and its translate by $1/2$ are admissible. Their sum repeats in two blocks. In the first row's initial block on the grid of size $12$, the unit $5$ puts a minus first after zero.

\section{A finite catalogue}\label{catalogue}

\subsection{A sharper test and small denominators}\label{s3.2}
Let $A_0$ be the allowable nonzero numerators on the grid of denominator $D$. Include all visible positions. Keep an invisible $y$ only if the total height there lies strictly between $0$ and $h$ in every conjugate. A cancelling pair needs one row high and another low. This test is necessary at every step since units lift.

\step{Discarding frequencies.} For each $q>1$ with $\varphi(q)\le D-1$, take $\xi$ of order $q$. Form the matrix with rows $d\in(\Z/qD)^\times$ and columns $a\in A_0$,
\[
 L_{d,a}=\xi^{\lfloor d b/D\rfloor},\qquad b\equiv d^{-1}a\pmod D,\quad 0<b<D .
\]
If $q\mid m$, lift $d$ to a unit modulo $Dm$. Formula \eqref{e3} and the block sum give $\sum_a f_a(j+\lfloor db/D\rfloor)=1$ after reindexing by $d$. The vector of Fourier coefficients at $\xi$ is in the kernel of $L$. Full column rank therefore excludes $q$. A nonzero minor modulo a prime $p\equiv1\bmod q$, with a root of exact order $q$, proves nonvanishing in characteristic zero. Retain every inconclusive $q$ and take their least common multiple $M_0$ (empty value one). By \S\ref{s3.1} a solution descends to a divisor of $M_0$, hence pulls back to step $M_0$. For reduced input a single search there suffices.

\begin{theorem}[Finite descent, computer-assisted] For reduced globally bounded $ {}_dF_{d-1}$ of orders $d\le4$ with least common denominator $N\le14$, every finite grade is realized at step one. \end{theorem} The counts below treat upper and lower lists as multisets, include the implicit lower $1$, and remove common parameters first. All remaining parameters lie in $(0,1]$. Distinct conjugates are counted separately.

\begin{center}\small
\begin{tabular}{r@{\qquad}rrrr@{\qquad}rrrrr}
\toprule
&\multicolumn{4}{c}{Order 3, by grade}&\multicolumn{5}{c}{Order 4, by grade}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-10}
$N$&1&2&3&$\infty$&1&2&3&4&$\infty$\\
\midrule
2&0&0&1&0&0&0&0&1&0\\
3&0&0&4&0&0&0&0&5&0\\
4&0&2&9&0&0&1&3&14&0\\
5&0&0&20&0&0&0&0&35&0\\
6&1&30&30&0&0&31&63&64&0\\
7&0&0&56&0&0&0&0&126&0\\
8&0&36&74&0&1&24&117&195&0\\
9&2&4&116&12&0&12&28&325&63\\
10&6&140&144&0&0&190&550&459&0\\
11&0&0&220&0&0&0&0&715&0\\
12&26&320&242&0&18&748&1573&917&0\\
13&0&0&364&0&0&0&0&1365&0\\
14&6&224&398&68&0&243&1425&1693&519\\
\bottomrule
\end{tabular}
\end{center}

This is a computer-assisted result. Section~\ref{s3.3} specifies the exhaustive calculation. Whether step one always suffices without bounds on denominator or order remains open here.

\subsection{How to verify the finite claims}\label{s3.3}
\begin{proof}
The enumeration first takes one representative per orbit. The Fourier test is needed only when the first grid fails. \step{Enumeration.} At each $N$ enumerate two disjoint multisets in $(0,1]$, of equal size at most four, with a lower $1$. Keep only lists of exact common denominator $N$. By Christol's criterion \cite{christol}, test global boundedness by checking that all interior prefix sums in every unit ordering are nonnegative. Reversing the order gives the upper bound $h$. The lower $1$ is the usual factorial parameter. Exact cancellation of common parameters reduces all normalized globally bounded inputs to this list, except the empty rational case. Indeed, with no surviving lower $1$ boundedness forces the interior sums to vanish by reversal.

For height one take the single alternating row. With all lower parameters integral, take one binomial factor per upper parameter. In other cases enumerate rows on the original grid and test whether $h$ of them sum to $v$. Only $h=2,3$ remain. A lookup of the complement of one row or of a pair suffices. The answer is invariant under simultaneous multiplication by any unit, which also lifts to every larger grid. We use one representative per orbit.

\step{Refining a negative test.} For each denominator $d$ of \S\ref{s3.1}, consider every unit numerator $a$ modulo $d$. For a unit $k$ modulo $N$ the possible images of $a$ are exactly the unit numerators congruent to $ka$ modulo $\gcd(N,d)$. Discard invisible points failing the height test in any such image. The common denominator of the remaining points and $N$ gives $D$. Try step one again. For the 115 orbits requiring this refinement, three succeeded immediately. Of the remaining 112, the respective counts for $M_0=1,2,3,6,30$ were $34,47,7,23,1$. All failed at $M_0$. The largest final grid had 1,080 points. To bound the frequency loop one may use $\varphi(q)^2\ge q/2$ by prime-power factorization.

\step{Exhaustiveness.} A row has a minus at each block boundary and zero at excluded points. At other points the domain is $\{-1,0,1\}$. In each unit ordering a path of prefix heights starts at zero after the initial minus, stays in $\{0,1\}$ and ends at one. Forward and backward passes delete a jump value only if no complete path uses it. Branch on every remaining choice at one unfixed position and repeat. Each leaf is checked against all units. Thus pruning loses no admissible row. The accompanying script and catalogue give the computation for all 14,614 reduced inputs including orders one and two.\end{proof}

The supplement includes \texttt{grades.csv} and the enumeration program. The program repeats the 591 nontrivial height-two orbit tests by a joint search. The positive witnesses in Section~\ref{s3.6} are stored separately from these decisions.

\step{A second check by separating inequalities.} The bounds on Fourier frequencies are unnecessary for an independent check of the negative entries. By \S\ref{s3.5}, a solution would give a decomposition $v=\sum \lambda_i w_i$ at step one with $\lambda_i>0$ rational and $\sum\lambda_i=h$. The same grid restrictions apply to these rows. Indeed, clearing denominators gives a decomposition of a multiple of $v$, and multiplying all heights by that integer changes neither the allowed projected denominators nor the strict interior tests.

On the resulting set $X$ of possible nonzero positions, list the rows by assigning zero or one to each interior prefix in the identity ordering, ending at one. Take consecutive differences and check alternation in all conjugate orders. To certify a negative result it suffices to give an integer vector $c$ on $X$ with
\[
       \langle c,v\rangle > h\max_w\langle c,w\rangle .
\]
The inequality contradicts the weighted sum directly. For example, for the row of data $(-2,0,0,0,1,1,-1,1,0)$ in ninths one may take $c(2/3)=-1$ and all other coordinates zero. The program \texttt{cone-check.py} obtains separating inequalities by enumerating small integral vectors. It finds one for each of the 112 negative unit orbits, reconstructs step-one decompositions for the positive entries, and checks all 363 projection witnesses from their signed lists. The search over small vectors is a verification for these particular inputs. Failure to find a separator in general would have no implication for integral descent.

\section{Recurrences of order two}\label{directions}
 Detect periodic directions by rational linear algebra. With at most one direction there is a single exceptional factor. Its two local spectra bound the possible scalar twists. Euler filters then bound the remaining progressions. With two directions the problem changes to factoring a binomial over a rational function field. We give the separate procedure in \S\ref{s16.1}--\S\ref{s16.4}.

\subsection{Conventions and scalar normalization}\label{s13.1}
No bound on differential order or on degrees of algebraic factors is part of the input. All arithmetic in the algorithm uses exact algebraic numbers. The argument gives a termination proof. Several of the finite searches would be very expensive.

\step{Conventions.} A filter for $g=(g_n)$ is a nonzero polynomial $P$ for which $\sum P(n)g_n z^n$ is algebraic. Sections, rational-ratio terms and factorizations refer to tails. Arbitrary finite repairs preserve grade by \S\ref{s1}. A progression of grade at most $a$ gives the same upper bound on all its subprogressions. Thus for a finite collection covering all indices the grade is the maximum of the section grades. Refine to a common modulus, pad with sequences of ones, then interleave. Zero tails have grade one.

\step{Scalar normalization.} For any finitely supported integer array $w$ on $\Q/\Z$ write
\[
 B_w(n)=\prod_{0<a\le1}(a)_n^{w(a)},\qquad
 b_w(c)=
 \begin{cases}
  1 & c\in\Q,\ c\le0,\ w(c)=1,\\
  1 & c\in\Q,\ c>0,\ w(c)=-1,\\
  0 &\text{otherwise}.
 \end{cases}
\]
For an admissible or empty row $w$, $b_w(c)$ is precisely the pole allowance at $-c$ in \eqref{e7}. A rational-ratio term of finite grade has balanced ratio and rational signed support. Indeed, apply the reciprocal theorem on progressions. Each algebraic term of rational ratio is balanced. Positive degree excess gives radius zero, and negative excess an entire nonpolynomial algebraic function. Neither is possible. Signed orders pull back as $v(mx)$, so \S\ref{s4.1} excludes nonrational classes. Moving parameters to representatives leaves a rational multiplier. A pole outside $\Q$ persists on restriction and is impossible by \eqref{e7}. Once such poles are excluded the algorithm of \S\ref{s5.2} applies, ignoring any nonrational zeros of the multiplier. They only supply polynomial factors.

\subsection{Factoring over a moving coordinate}\label{sfactorinput}
We recall the precise inputs from \cite[\S\S3--4, 9 and 12.2]{hexagon:2612.06737v1}. A recurrent sequence has finite shift span over $K$. Work modulo eventual equality. The reduced $K$-algebra generated by the shifts of the target and the proposed factors has finitely many minimal primes. A common power $\tau=\sigma^l$ fixes them. Their fraction fields $E$ describe components on progressions of step $l$. After refinement, identities on each component hold on the corresponding progressions. The field $K$ is relatively algebraically closed in $E$.

In each component let $F=K(t)$ with $t$ transcendental, $F$ relatively algebraically closed in $E$, and $\tau$ acting by a fractional linear transformation on $t$. Suppose the target $f$ is nonzero in every component and, for each positive multiple of $l$ with corresponding shift $\rho$, one has $\rho f/f\in F^\times$ and
\[
                 \operatorname{div}(\rho f/f)=\rho[P]-[P] .\tag{9}\label{e10}
\]
Here $P$ is a closed point with infinite orbit.
\begin{lemma}[Factor lemma, \cite{hexagon:2612.06737v1}]\label{factorinput}
If $f$ is a product of finitely many recurrent factors, there is a common progression length on each of whose residue classes all but at most one factor have rational successive ratio. The exceptional factor may depend on the residue.
\end{lemma}
We will use the divisor calculation of the same lemma. After refinement the factor ratios belong to $F$ and their divisors on infinite orbits have the form $\rho E_i-E_i$ with $E_i$ effective and $\sum E_i=[P]$. On finite orbits a further common power kills the divisor contributions. For a rank-two state without a periodic direction, its projective coordinate gives the required field and moving point. In arbitrary rank the proof with a moving hyperplane gives the same factor conclusion under the hypothesis of Theorem~\ref{mainI}. The argument for a cover branched only at zero and infinity is given in \cite[\S12.2]{hexagon:2612.06737v1}.

\subsection{Transfers and algebraic coefficients}\label{stransferinput}
At a class $x\in\C/\Z$ compute orders at $n=-x$. For a rational matrix $T$ let $\nu_{-x}(T)$ be the minimum order of its nonzero entries. For the transfer $T$ from $X_{n-L}$ to $X_{n+L}$ put
\[
 p_x=-\nu_{-x}(T),\qquad q_x=-\nu_{-x}(T^{-1}).
\]
Only finitely many steps can be singular in this local ring. Extending the transfer or changing rational basis therefore multiplies at the ends by regular invertible matrices for large $L$. This proves stabilization and basis independence.
\begin{lemma}[Transfer bound, {\cite[\S4]{hexagon:2612.06737v1}}]
For an algebraic generating series in a basis of its shift space, $p_x,q_x\le1$ at every class. Equivalently all elementary orders of a distant transfer lie in $\{-1,0,1\}$.
\end{lemma}
The local calculation in \cite[\S4.1]{hexagon:2612.06737v1} uses a polynomial in $\theta=z\,d/dz$ to remove finitely many Puiseux exponents simultaneously on all branches. Clearing denominators and truncating an inverse unit then expresses the result in the lattice of distant shifts. We will need the coefficient functional behind that calculation in Section~\ref{s14.2}.
\subsection{Finding the periodic directions}\label{s13.2}
Petkov\v{s}ek's Hyper algorithm \cite{hyp} finds hypergeometric solutions of polynomial recurrences. Van Hoeij \cite{vh} uses finite singularities of the operator to constrain their ratios. Here a line fixed by one shift corresponds to such a ratio, but two lines may be exchanged. This is where the interlacings of hypergeometric sequences in Hendriks and Singer's work on Liouvillian solutions \cite{hs} enter the picture. We give a direct rank-two test because we need the number of periodic directions and the action on them, even when the specified solution lies on none of them.

Discard zero outer coefficients and handle order zero or one by \S\ref{s13.1}. Move the initial index beyond all singularities, retaining the original index variable. Write the state as $X_n=(a_n,a_{n-1})^{\mathsf t}$ with invertible forward matrix $M$. A zero state gives a zero tail. A periodic direction is a line with $\sigma^j L=M_j L$ for some $j>0$, rational by \S\ref{sfactorinput}.

\begin{proof}[Detection of periodic directions] First we bound the period to be tested and then the degrees of its rational solutions. \step{Only steps one and two need inspection.} The shift transport permutes periodic directions. If there are at most two, its square fixes both when present. If there are at least three, use three as a rational projective frame. In this frame a common iterate acts projectively as the identity. Comparing the two ways of making one additional step shows the projective one-step matrix is periodic as a rational function of $n$. It is therefore constant and of finite order. Such a matrix has at least two fixed lines over $\C$, including in the identity case. Thus testing step two distinguishes zero, one and at least two. A unique direction is fixed at step one.

\step{The rational test.} At step $j$ clear denominators to obtain a polynomial matrix $A$. Write a line as a primitive polynomial column $v$. Then
\[
              A(n)v(n)=\lambda H(n)v(n+j),\qquad
              H\text{ monic},\quad H\mid\det A,\quad \lambda\ne0 .
\]
Indeed the scalar is polynomial by primitivity at the right and divides the determinant by the adjugate identity at the left. Enumerate the finitely many $H$.

For a fixed $H$, take the row of a given coordinate in the products of $A/H$ of lengths $0,1,2$ with step $j$. A dependence with polynomial coefficients $p_i$ gives for that coordinate $y$ of $v$
\[
                         \sum_{i=0}^2 p_i(n)\lambda^i y(n+ij)=0 .
\]
Choose a nonzero coordinate. Comparison at the largest coefficient degree $D$ gives a nonzero polynomial $\sum_i [n^D]p_i\,\lambda^i=0$. Try its nonzero roots for each coordinate.

With $\lambda$ fixed, substitute $n^e$ and expand at infinity after division by $n^{D+e}$. The first coefficient not identically zero in $e$ exists. Otherwise the operator kills all monomials, impossible by the Vandermonde matrix at the distinct shifts. This coefficient must vanish at the degree of a polynomial solution, since lower monomials cannot contribute yet. Thus all coordinate degrees are bounded. Solve the column equation by linear algebra. Vanishing of pairwise determinants tests whether the resulting spaces span just one direction over $K$. This also proves that algebraic-number arithmetic finds all directions needed even if the original search allows complex constants.\end{proof}

\subsection{The nonsplit cases}\label{s13.3}
With at least two directions, diagonalize the step-two system in a rational basis and apply Section~\ref{split} to both parities. With exactly one direction $L$, test whether the given state lies in it at one sufficiently large ordinary index. If so the observation is a scalar rational-ratio term. Otherwise the state avoids $L$ throughout the tail. We are left with this latter case and the case of no periodic direction.

\step{Cyclicity on every step.} The observed covector is the first coordinate. Its kernel cannot be the unique direction, since that kernel is not invariant under the companion matrix. Thus it has infinite orbit. The observation and its next value on any progression give an invertible rational change of state. The two state entries are independent over $K$ on each progression. A dependence would put the state in a rational line there, and comparison at consecutive indices of the progression makes that line periodic. This is impossible in both cases.

With no periodic direction apply \S\ref{sfactorinput}. With one, choose a rational covector having kernel $L$ and write $u_n$ for its value. This is a nonzero rational-ratio term. Adjoin it and its inverse in \S\ref{sfactorinput}. Then $t=a/u$ has an affine shift law, and infinity is the unique periodic point. An algebraic value of $t$ in a component would be rational by relative closure over $K$, contradicting uniqueness. The normalization used in \S\ref{sfactorinput} can branch only at infinity. In degree $e$ this gives $2g-2\le-2e+(e-1)$, so $e=1$. Finally $a=ut$ gives \eqref{e10} with the moving point zero. The factor lemma again applies.

\begin{corollary}
Any finite factorization yields on each residue $r$ of a common step $m$ a representation
\[
        a_{mj+r}=y_j\,R(j)\eta^j\prod_{i=1}^h B_{w_i}(j),
         \qquad 0\le r<m .
\]
Here $y$ is algebraic, the $w_i$ are nonempty admissible rows, and $R$ is rational with pole orders at $-c$ at most $\sum_i b_{w_i}(c)$. The cost is $1+h$.
\end{corollary}

Indeed, polynomial times geometric factors of empty data can be absorbed into $y$, and there has to be an exceptional factor by cyclicity. Conversely one distributes the poles as in \S\ref{s5.2}, putting the numerator and geometric part into any one factor. When $h=0$ take $R=1$, $\eta=1$ by absorption. In the no-direction case the shift space of $y$ is simple and stays simple on every progression, by cyclicity and invariance under scalar twist. Its algebraicity imposes a stronger restriction than a width bound alone.

\section{The spectra of an algebraic factor}\label{spectra}

\subsection{Reading spectra from a transfer}\label{s14.1}
Let $y(z)$ be algebraic, with coefficients spanning a simple shift space of rank two. At a class $x$ let $P_x$ count the elementary orders $-1$ and $Q_x$ count the orders $+1$ of its forward transfer. The other orders are zero by \S\ref{stransferinput}. Thus $\ord\det T=Q_x-P_x$. Use $z^c$ at both ends, with $c\equiv-x$.

\begin{lemma}[Spectral lemma]
There is a finite monodromy representation $V$ with no trivial constituent for which $P_x$ and $Q_x$ are the multiplicities of $e^{-2\pi i x}$ in $M_0$ and $M_\infty^{-1}$ respectively. Both counts vanish for $x\notin\Q/\Z$, and $P_0\ge1$. Here $M_0,M_\infty$ denote positive local loops in their own coordinates.
\end{lemma}

\begin{proof}
We remove the rational constituent and compare the two distant shift lattices by a coefficient functional. \step{A branch space.} The series cannot be rational. An exponential polynomial tail has shift space a sum of rank-one spaces by exponential independence. Subtract from $y$ its average over all branches, which is rational, and call the result $v$. Let $V$ be the span of all continuations of $v$. It is nonzero, is generated by a vector fixed at zero, and has no trivial constituent by finite group averaging. Consequently it contains no nonzero subrepresentation with trivial monodromy away from zero and infinity. Indeed such constituents are characters of the cyclic image of a single loop. The projection of the generating vector onto any nontrivial such character vanishes. This proves the assertion without assuming that $V$ is simple.

Every polynomial recurrence for $y$ becomes a Laurent differential expression with Laurent polynomial value. Averaging commutes with differentiation and single-valued multiplication, so that expression kills $v$ and hence $V$. Consider
\[
                       U=\sum_{j\in\Z}\C[\theta]\, z^j v .
\]
This module has no $\C[\theta]$-torsion. An expression $D v$ killed by a polynomial in $\theta$ is a finite sum of Puiseux monomials by expansion at zero. The map $D$ on $V$ is equivariant, with image spanned by continuations of $Dv$. Such an image is zero by the preceding paragraph and semisimplicity.

\step{Localizing without adding relations.} Write $S$ for the $K$-space of shifts of the coefficient tail. Regard $U$ as a module over $\C[n]$ by $n\mapsto\theta$. We claim that
\[
 \Phi:S\longrightarrow \C(\theta)\otimes_{\C[\theta]}U,\qquad
 y_{n-j}\longmapsto 1\otimes z^jv
\]
is an isomorphism, identifying $K$ with $\C(\theta)$. Indeed, clear denominators in a relation and write it as $\sum_j p_j(n)y_{n-j}=0$. Then $D=\sum_j p_j(\theta)z^j$ sends $y$ to a Laurent polynomial, since the coefficients vanish on a tail. The same Laurent polynomial is obtained on every branch. Subtracting the average gives $Dv=0$. This proves well-definedness even for relations valid only eventually.

The shift on the target is induced by $z^{-1}$, since
$z^{-1}p(\theta)=p(\theta+1)z^{-1}$. It takes the image of index $j$ to that of $j-1$, as required. Multiplication by $z$ gives its inverse and both operations extend to the localization by translating denominators. Hence the kernel is a shift submodule. The map is onto from the generators and is nonzero because $v\ne0$ and $U$ is torsion-free. Simplicity makes the kernel zero. In particular we have identified the two spaces before choosing any endpoint lattices.

\subsection{The two distant lattices}\label{s14.2}
Work over the local ring $\OO=\C[\theta]_{(\theta-c)}$, with uniformizer $\theta-c$. Fix $L$ sufficiently large for the chosen representative $c$. In $U\otimes\OO$ let
\[
                L_-=\sum_{j\ge L}\OO z^j v,\qquad
                L_+=\sum_{j\le-L}\OO z^j v .
\]
These are free lattices of rank two. At either end all transitions between consecutive states are invertible over $\OO$. Hence the two consecutive generators nearest that end's cutoff generate the whole lattice and are independent. Moving a cutoff farther does not change its lattice. For instance, with state $(y_n,y_{n-1})^{\mathsf t}$ the backward endpoint has exponents $L,L+1$, and the forward endpoint has exponents $-L,1-L$. Replacing $1-L$ by $-L-1$ in the forward pair costs one invertible step over $\OO$. Thus the rows expressing $L_+$ in $L_-$ give the forward transfer up to invertible endpoint changes. In Smith coordinates a row of order $e$ contributes $\max(-e,0)$ to the length of $L_+/(L_+\cap L_-)$ and $\max(e,0)$ to the opposite quotient. This fixes the signs independently of the choice of state.

\step{A coefficient functional.} Evaluate an expression $D v$ simultaneously on $V$ by the linear functional
\[
                      g\longmapsto [z^c]_0 Dg .
\]
Use zero for an absent exponent. This is well defined because every expression vanishing on $v$ vanishes on all its continuations. Extend over $\OO$ by evaluating its scalars at $c$. It is supported on the $M_0$-eigenspace with eigenvalue $e^{2\pi i c}$ and kills $L_-$ when $L$ is large.

The kernel is exactly $L_-$. Clear the local unit denominators. If the functional vanishes, none of the expressions $Dg$ on a basis has exponent $c$. Kill all their other exponents below an arbitrarily high cutoff by a polynomial $A(\theta)$ with $A(c)\ne0$. Solving simultaneously on the Wronskian of the basis as in \cite[\S4.1]{hexagon:2612.06737v1} gives
\[
                  A(\theta)D v=\sum_i r_i(z)\theta^i v,\qquad
                      r_i\in\C(z),\quad \ord_0 r_i\ge L .
\]
Clear with a polynomial of constant term one. Truncate its reciprocal far enough that the error, multiplied by the entire finite expression $A(\theta)D$, has every shift exponent at least $L$. This puts $A(\theta)D v$ in $L_-$, and $A$ is a unit here.

The image of $L_+$ is the full dual of the indicated eigenspace. Its generators read all sufficiently high Puiseux coefficients in that class. A nonzero eigenvector missed by all of them would be a finite sum of powers, excluded in \S\ref{s14.1}. Thus the image dimension equals the length of $L_+/(L_+\cap L_-)$, namely $P_x$ by elementary divisors. At infinity write $u=1/z$. The same functional reads $[u^{-c}]$ and its kernel is $L_+$, because $z^j=u^{-j}$ and $u\,d/du=-\theta$. A positive loop in $u$ multiplies that term by $e^{-2\pi i c}$, so the eigenvalue for $M_\infty^{-1}$ is $e^{2\pi i c}=e^{-2\pi i x}$. This opposite quotient counts $Q_x$. Finite monodromy makes both eigenvalues roots of unity whenever the corresponding quotient is nonzero. The nonzero vector $v$ fixed at zero proves $P_0\ge1$.\end{proof}

\subsection{A two-step interlacing bound}\label{s14.3}
Identify both spectra with points $x$ on the circle via $e^{-2\pi i x}$. Write $P(J)=\sum_{x\in J}P_x$ and similarly for $Q$.

\begin{lemma}[Arc inequality]
After multiplication by any common unit, every proper closed arc $J$ of positive length with right endpoint off both spectra satisfies
\[
                        P(J)-Q(\operatorname{int}J)\le2 .
\]
The use of the open interior on the right permits a common eigenvalue at the left endpoint.
\end{lemma}

\begin{proof}
We bound the codimension of the space on which the two end loops agree. On that space the endpoint convention will matter. \step{Away from the ends.} A recurrence of span two, multiplied by a power of $z$, gives an equation $\sum_{i=0}^2 z^i R_i(\theta)=0$ on $V$. In ordinary derivatives write this as $\sum_{i=0}^D a_i(z)\partial_z^i$. Its top coefficient is $z^D$ times a nonzero polynomial of degree at most two. At a nonzero finite point $b$ with top coefficient of order $e$ we claim $\operatorname{rank}(M_b-I)\le e$.

Indeed choose a basis for the nonidentity eigenspaces by eliminating equal leading powers within each eigenvalue. Its leading exponents are distinct and nonintegral. Put $l=\max_i(i-\ord_b a_i)$, so $l\ge D-e$. Each exponent must be a root of
\[
                \sum_{i-\ord_b a_i=l}
              [(z-b)^{i-l}]a_i\ \cdot T(T-1)\cdots(T-i+1).
\]
This polynomial is nonzero by distinct degrees. When $l>0$ all terms contain the first $l$ falling factors. Thus at most $e$ nonintegral roots occur. Finite monodromy gives the claim. Summing over $b$ gives at most two.

\step{Comparison.} Choose based loops with product relation $M_0(\prod_b M_b)M_\infty=I$. On the common fixed subspace $H$ of the middle loops, of codimension at most two, $M_0=M_\infty^{-1}$. Use a common invariant Hermitian metric. Failure of the inequality would give a nonzero vector in $H$ supported on $J$ for the first operator and outside the interior of $J$ for the second, by dimension counting. Rotate both by the midpoint phase sending the arc center to one. Their real quadratic forms on that vector are equal, yet bounded on opposite sides by the endpoint cosine times its squared norm. Equality forces both supports to lie at the left endpoint only.

This gives a common eigenline fixed by all middle loops, excluded by \S\ref{s14.1}. Finally a unit action on roots of unity extends to a field automorphism of $\C$. Conjugating the finite matrix group preserves the ranks and the exclusion of that eigenline. Averaging a new metric proves the assertion for every unit.\end{proof}

\subsection{A bound on the scalar twists}\label{s14.4}
For a long forward transfer of the input write $\nu_x=\nu_{-x}(T)$ and $d_x=\ord_{-x}\det T$. Under passage to $mj+r$ these become $\nu_{mx},d_{mx}$ at $x$, since $r$ is integral. A rational basis change at the two distant endpoints has no effect. In \S\ref{s13.3} put $w=\sum_i w_i$.

\step{No periodic direction.} In the system for $y$ the minimum order and determinant order are
\[
                       \nu_{mx}-w(x),\qquad d_{mx}-2w(x).
\]
In particular the $d_x$ must be supported on rational classes by the spectral lemma. At zero the first order is $-1$ since $P_0\ge1$. Therefore $h=-1-\nu_0$ is forced. Reject a negative value. At every boundary $j/m$ the same lower bound $-1$ forces all $h$ rows to have a minus there, and $P_{j/m}\ge1$.

Let $N$ be a denominator of the support of $d$, using $1$ for empty support. No row can use a position whose projection $mx$ has order $D'>N$. Otherwise multiply by a common unit carrying that projection to $1/D'$. All determinant data still project to the grid of denominator $N$, and all rows still alternate. Start at the preceding boundary and stop just after the first interior row jump, before the next determinant grid point and avoiding all further jumps of either spectrum.

In this arc the left endpoint contributes at least one to $P(J)$. In its interior $P-Q=2w$ since $d$ vanishes there. At the first jump every moving row jumps up. Thus $P(J)-Q(\operatorname{int}J)\ge3$, contrary to \S\ref{s14.3}. This controls even positions invisible in the input determinant.

\step{One periodic direction.} Use $u$ from \S\ref{s13.3}. Its section is a rational combination of two consecutive observations by cyclicity. Divide by $B_w$ and clear denominators. The result is algebraic, since sectioning, shifting and polynomial multiplication preserve algebraicity and shifts of $B_w$ have rational quotients. Thus $u$ is balanced and its signed data $v$ are rationally supported. By \S\ref{s4.1}, $v(mx)-w(x)$ is an admissible or empty row. The rows extended by this row sum to $v(mx)$. Hence $h=-v(0)$ or $-v(0)-1$, and both bounds of \S\ref{s3.1} apply with a denominator of $v$. If $v=0$, there are no rows.

In either case \S\ref{s3.1}, starting with \eqref{e4}, bounds the block period of every row. A witness with $m$ blocks is pulled back from rows with $m'=\gcd(m,M)$ blocks on the finite grid $Dm'$. Empty arrays require only $m'=1$. We next bound any extra step required by $y$.

\section{Euler filters and arithmetic progressions}\label{filter}

\subsection{Testing a polynomial filter}\label{s15.1}
Let $g_n$ be any recurrent sequence over a number field. Given finite pole allowances $b(c)\ge0$ at individual locations, we need to decide whether there is a filter $P$ for $g$ with $\ord_{-c}P\le b(c)$. Only the values at effectively determined algebraic numbers will be needed.

\begin{proof}[Construction of the filter test] Our task is to find a finite list of possible roots without first knowing whether a filter exists. \step{The minimal filter.} Work in the $\C[n]$-module of tail sequences modulo those with algebraic generating series. This quotient is stable under shifts in both directions, with the usual translation of polynomial scalars. The annihilator ideal of $[g]$ is zero or has a unique monic generator $D$. In the latter case take a recurrence
\[
                 \sum_{i=0}^l A_i(n)g_{n+i}=0,\qquad
                 A_i\in\overline{\Q}[n],\quad A_0 A_l\ne0 .
\]
The class $[g_{n+i}]$ has annihilator generated by $D(n+i)$. If $m(u)$ denotes root multiplicity in $D$, the recurrence gives
\[
                  m(u)\le\ord_u A_0+\max_{i=1,\ldots,l}m(u+i).
\]
Indeed the annihilator of the sum of the other terms contains the least common multiple of their annihilators. The analogous inequality at the last term works from the other side. For $l=0$ the tail is zero.

In a nonempty class modulo $\Z$ let $u_-,u_+$ be its first and last roots in integer order. Then $A_l(u_--l)=A_0(u_+)=0$. Also $m(u)\le\deg A_0$ by the inequality, iterating to the right and summing along a strictly increasing chain. Thus a finite list of possible roots and multiplicities is known even before deciding existence. Use the union of all integer intervals between possible endpoints.

\step{The test.} Take as $P$ the product over that list of $(n-u)^{\min(\deg A_0,b(-u))}$, using each root once. An allowed filter exists exactly when this particular $P$ works. Necessity follows since the minimal filter must divide it, sufficiency by construction. Test algebraicity with Bostan, Salvy and Singer \cite[arXiv version, Theorem 7 and Algorithm 1]{bss}. All inputs to that test are obtained by coefficient extraction in reverse, converting recurrences to differential equations and killing polynomial forcing.

For number fields, expand in a rational basis. Each rational component is D-finite effectively by expanding the rational system in that basis. Algebraicity is equivalent to algebraicity of all components. Indeed a complex polynomial relation on an algebraic-number series descends by linear dependence to its coefficient field, and the components are linear combinations of the field conjugates. This also justifies allowing filters with arbitrary complex coefficients in the existence question.\end{proof}

\subsection{Transporting the pole allowance}\label{s15.2}
Take one of the finite possibilities $m'$ from \S\ref{s14.4}, a residue $r'<m'$ and admissible rows $w_i$ on its bounded grid, each with all boundary minuses. Form the sequence and the allowance
\[
              G_n=\frac{a_{m'n+r'}}{\prod_i B_{w_i}(n)},\qquad
              b(c)=\sum_i b_{w_i}(c).
\]
They are effective. In particular, a recurrence for $G$ follows from the two-step state by restriction and scalar twist. For empty rows use the empty product and zero allowance.

\step{Restriction identity.} On a further section $n=kj+l$, $0\le l<k$, put $\widehat w(x)=w(kx)$. The row remains admissible or empty. Indeed after a unit permutation a pulled-back row consists of $k$ translated copies of the conjugate original row, with the same alternation across each boundary. For a geometric constant $\eta$ and nonzero rational $Q_w$,
\[
 B_w(kj+l)=\eta^j Q_w(j)B_{\widehat w}(j),\qquad
 b_{\widehat w}(c)+\ord_{-c} Q_w=b_w(kc-l).
\]
To see this, group the factors in each rising factorial by residue modulo $k$. The new parameters are $(a+l+i)/k$, $0\le i<k$. Those exceeding one move down by one. Such a move contributes a factor $(j+c)^{w(a)}$ up to a constant, with $0<c\le l/k$ the new representative. For example, if $k=3$, $l=1$ and $a=1$, the three parameters are $2/3,1,4/3$. Moving $4/3$ to $1/3$ contributes a multiple of $(j+1/3)^{w(0)}$. Here $c=1/3$ is positive but $kc-l=0$. In general the range $0<c\le l/k$ is exactly where the two tests for positivity of $c$ and $kc-l$ differ, including the endpoint for $a=1$. Everywhere else the allowances already agree. The identity holds also outside rational classes, where both sides are zero.

We say that a section \emph{passes} if its quotient $(G_{kj+l})_j$ has a polynomial filter $P(j)$ with
\[
                         \ord_{-c}P\le b(kc-l)\quad\text{for every }c .
\]
This is precisely the representation in \S\ref{s13.3} with pulled-back rows. Indeed put $Q=\prod Q_{w_i}$. After removal of canonical lifted rows the residual is $G_{kj+l}Q(j)$ up to a geometric factor. In a representation its rational multiplier $R$ has allowed poles. Therefore $Q/R$ times the section is algebraic up to scale, and the numerator of $Q/R$ in lowest terms is an allowed filter. Conversely a passing filter gives $R=Q/P$, with the required bounds by the identity. When there are no rows this just tests algebraicity. In particular a zero allowance forbids every root, since a nonconstant complex polynomial has a zero.

If a single such section passes, $G$ itself has some polynomial filter without restrictions. Indeed on a fixed residue the observation and its next $k$-step value span the twisted state by \S\ref{s13.3}. Every other residue is a rational combination of these two sequences. Clear denominators separately and multiply all the rescaled filters in the original index. Each residue then gives an algebraic series. Interleaving proves the claim.

\subsection{Bounding the remaining section length}\label{s15.3}
Take a differential annihilator of $G(z)=\sum G_n z^n$, and let $S$ be the finite set of nonzero finite zeros of its leading coefficient in ordinary derivatives. Compute
\[
       L=\lcm\{\operatorname{ord}(\alpha/\beta):
             \alpha,\beta\in S,\ \alpha/\beta\text{ a root of unity}\},
\]
using $1$ for an empty set. The orders are effective by the bound for $\varphi$ in \S\ref{s3.1}.

\begin{lemma}[Section lemma]
If $kj+l$ passes as in \S\ref{s15.2}, then the entire residue of $l$ modulo $\delta=\gcd(k,L)$ passes.
\end{lemma}

\begin{proof}
By \S\ref{s15.2} some nonzero polynomial in $\theta$ sends $G$ to an algebraic series. Thus $G$ converges near zero and its continuations have moderate growth on sectors at all punctures, including infinity. For convergence divide coefficients on a tail by the polynomial. For growth factor the Euler polynomial into linear factors and solve each by integrating $z^{-\lambda}f(z)\,dz/z$ and multiplying by $z^\lambda$. Power bounds on sectors are preserved, allowing a larger exponent for logarithms. Derivatives have the same property on smaller sectors by Cauchy's estimate.

For a passing filter $P$ put $H=P((\theta-l)/k)G$. The sum $\sum_{\zeta^k=1}\zeta^{-l}H(\zeta z)$ is algebraic by the section hypothesis. Group by cosets of $\mu_\delta$ in $\mu_k$. Different groups have disjoint possible singular sets away from zero and infinity. An intersection would make a quotient of rotations a root of unity in $S/S$, hence in $\mu_\delta$.

\step{Separating one coset.} Denote its sum by $F$ and the full sum by $A$. Take a small nonzero base point in the common Taylor disc. Work in the fundamental group $\Pi$ of the sphere punctured at $0,\infty$ and all possible rotated finite singularities. Differential operators in $\theta$ add no ordinary finite singularities. The chosen coset has a set $S_F$ of possible finite nonzero punctures disjoint from the corresponding sets of the others. Let $N$ be the normal closure of small based loops about $S_F$. Every other sum extends across these points on every continued branch. Thus even the conjugate loops act trivially there. For $g\in N$ we have
\[
                  gF-F=gA-A .
\]
The right side takes only finitely many values, so $NF$ is finite.

Let $N'$ be the corresponding normal closure for all remaining finite nonzero punctures. It fixes every branch of $F$. Filling in all finite nonzero punctures gives $\Pi/(NN')\simeq\Z$, generated by the small loop $\gamma$ at zero. Every element can thus be written $g g'\gamma^j$, with $g\in N$, $g'\in N'$. Acting from the left, the rightmost power fixes the initial Taylor germ, and so does $g'$. Hence the full orbit is precisely $NF$. This argument needs no invariance of an arbitrary continued branch under $\gamma$.

The elementary symmetric functions of the orbit are single-valued. The sector bounds above, on finitely many sectors covering a punctured neighbourhood, give at most poles at every missing point. Thus the symmetric functions are rational and $F$ is algebraic.

The identity coset gives the residue $r=l\bmod\delta$, with filter $P((\delta j+r-l)/k)$. Indeed the sum for the identity coset is $\delta z^r$ times the filtered series evaluated at $z^\delta$. Passing to the variable $z^{1/\delta}$ preserves algebraicity. At $j=-c$ its allowed multiplicity is exactly $b(\delta c-r)$ by substitution. This proves the lemma.\end{proof}

Enumerate the candidate base rows and residues, then all $\delta\mid L$ and their residues, testing by \S\ref{s15.1}. Record each passing progression with cost $h+1$. Necessity follows by shortening first the rows, then the residual. Sufficiency follows by interleaving. Take the least cost threshold covering all indices, or infinity if none does. This finishes both nonsplit cases.

\section{The split case}\label{split}

\subsection{The split case and a moving polynomial}\label{s16.1}
On either parity a rational basis of two invariant lines gives a sum $f=v+u$ of at most two nonzero rational-ratio terms. Absorb the rational observation coefficients into those terms. Zero or one term was settled in \S\ref{s13.1}. Let $\Delta$ denote the signed data of $u/v$, initially allowing complex classes.

If $\Delta=0$ then $u/v=C(n)\lambda^n$ with $C$ rational. If $\lambda$ is a root of unity, split by its order and apply \S\ref{s13.1} to each section, testing identically zero coefficients as rational identities. Otherwise use $t_n=\lambda^n$. If $\Delta\ne0$, put $g=\gcd_x|\Delta(x)|$ over nonzero entries and choose a rational-ratio term $t$ with data $\Delta/g$ by moving parameters to representatives. Choose its geometric factor by taking a $g$th root. Thus in the two cases
\[
    f=v(1+C(n)t^g),\qquad C\in K^\times ,
\]
using $g=1$ in the purely geometric case. Constants are effective by normalization on a tail. No positive power of $t$ on any progression is rational. Indeed a rational shift quotient has zero signed orders, and for a geometric term its limiting multiplier would have to be one.

\step{A cover of the torus.} In the ring of \S\ref{sfactorinput} adjoin the terms $v,t$ and their reciprocals. In every component $t$ is transcendental over $K$ by the preceding test. Its action is multiplicative and only zero and infinity can be periodic. A nonzero finite periodic point would be rational by \S\ref{sfactorinput} and give the excluded shift quotient. By \cite[\S12.2]{hexagon:2612.06737v1}, if the relative algebraic closure of $K(t)$ has degree $d$, it is generated by $W$ with $W^d=D(n)t$ and $\tau W/W\in K^\times$ for the component step $\tau$. In fact this element already generates by its geometric degree.

For $\Delta\ne0$ the step data of $t$ still have gcd one. Taking signed orders in $(\tau W/W)^d$ forces $d=1$. Use $W=t$. For $\Delta=0$ the orders of $\tau D/D$ are divisible by $d$ pointwise. Along each translation class the orders of $D$ are constant modulo $d$, hence zero modulo $d$ by finite support. Removing a rational $d$th root gives $W^d=t$, with constant step multiplier of infinite order.

In the geometric case it suffices to obtain necessary conditions on one progression, as proved in \S\ref{s16.3}. To specialize $W$, adjoin the actual exponential sequence $(\lambda^{1/d})^n$ to the ring. This is an integral extension. A minimal prime over the chosen minimal prime exists by lying over and minimality. In its fraction field the new sequence equals $W$ times a root of unity. Thus the fraction field is unchanged and $W$ can be evaluated on a progression of this component.

\subsection{Separating the terms in each factor}\label{s16.2}
Suppose $f=\prod y_i$ with each $y_i$ algebraic. Work over $K(W)$ and put $B(T)=1+C T^{gd}$ using \S\ref{s16.1}. All its zeros lie on infinite orbits. In particular $f$ is nonzero in the component. In \eqref{e10} replace $[P]$ by the effective zero divisor of $B$. Its pole, a multiple of infinity, is fixed. The proof of \S\ref{sfactorinput} gives effective subdivisors summing to that zero divisor on the infinite orbits. The corresponding polynomials $Q_i\in K[T]$, normalized by $Q_i(0)=1$, satisfy
\[
        \prod_i Q_i=B,\qquad
        \frac{\rho y_i}{y_i}=r_i(n)\frac{\rho Q_i(W)}{Q_i(W)},\quad r_i\in K^\times .
\]
Indeed each subdivisor consists of closed points, and the residual ratios have divisor zero.

After sectioning this gives $y_i=b_i Q_i(W)$ for rational-ratio terms $b_i$. To justify division at zeros, the identities after clearing denominators hold also for the second iterate. The values of $B(W)$ cannot vanish at adjacent indices on a tail of this section. Two such zeros would make the step ratio of $C W^{gd}$ equal to one, which happens only finitely often by \S\ref{s16.1}. At a zero of $Q_i(W)$ the first identity forces $y_i=0$ using its nonzero neighbor. At nonzeros propagate the quotient across an isolated zero by the second identity. This produces $b_i$ on the full tail, and $\prod b_i=v$ by the step laws and equality at nonzeros.

\begin{lemma}[Separation] Each nonzero summand of $b_i Q_i(W)$ is itself algebraic as a generating series.\end{lemma}\begin{proof}
We isolate the powers by shifts first. Finite monodromy will then let us remove the polynomial used to clear denominators. First, distinct powers give pairwise nonisomorphic one-dimensional shift modules over $K$, by the power test in \S\ref{s16.1}. Their abstract direct sum maps injectively to sequences. Indeed any nonzero kernel contains a simple submodule, and the coordinate projections of a simple submodule can be nonzero in only one position. The same argument, or semisimplicity of a sum of simple modules, shows that the shifts of the sum span every summand. Clear a common polynomial denominator. Some single polynomial $P(n)$ therefore makes all the summands algebraic simultaneously.

\step{Removing the common polynomial.} Write $Y$ for the algebraic sum and $H_j$ for one of its summand series, choosing arbitrary Taylor repairs. Put $A_j=P(\theta)H_j$. We know that each $A_j$ is algebraic. Since $H_j$ has rational coefficient ratio, so does $A_j$ on a tail, with the same signed data. A polynomial in the index changes those data by a telescoping difference. Balance and Lemma~\ref{red} therefore put each summand in the form $R_j(n)\alpha_j^n B_{w_j}(n)$ with rational $R_j$ and admissible or empty $w_j$. In particular its series converges near zero.

Take the span of the branches of $Y$, all $A_j$, and $P(\theta)Y$ on a common punctured sphere. Include the finitely many canonical series used below and their required Euler derivatives. The monodromy group on this space is finite, being a subgroup of a product of finite permutation groups. Use the central projections onto its isotypic components. Any such projection acts by a fixed linear combination of continuations. It therefore commutes with applying an Euler polynomial, as a map from each branch space to its image.

For a nonempty row let $B_j$ denote the corresponding canonical series scaled by $\alpha_j$. Its branches span an irreducible nontrivial representation $V_j$ by Lemma~\ref{red}. Clearing the rational multiplier for $A_j$ gives
\[
          D_j(\theta)A_j=J_j(\theta)B_j+p_j(z)
\]
with $D_j,J_j$ nonzero polynomials and $p_j$ a polynomial from finite repairs. On $V_j$ the map $J_j(\theta)$ is injective by the reflection argument of \S\ref{s4.1}. Apply the projection onto the complement of the $V_j$-type, including the trivial component. Its image on $A_j$ solves an Euler equation with right side $p_j$. The small loop at zero fixes $A_j$ and commutes with the projection. Thus the projected algebraic germ is single-valued there. It may have a pole, so expand it as a Laurent series. At each integer $n$ outside the support of $p_j$ its coefficient is killed by $D_j(n)$. Only finitely many integers are roots of $D_j$. The projection is therefore a Laurent polynomial, and in particular belongs to the trivial representation. This rules out both a second nontrivial type and an infinite rational tail in the trivial part. For an empty row $A_j$ itself is rational by Proposition~\ref{pole}.

\step{Distinguishing the representations.} The nonempty types in one factor are pairwise inequivalent. For $\Delta\ne0$ the endpoint spectra recover the signed arrays, which differ by a nonzero multiple of the data of $W$ on this progression. In the geometric case the nonidentity reflection occurs at $1/\alpha_j$, and the multipliers are distinct because the step multiplier of $W$ has infinite order. At this point the other canonical equations are ordinary. These comparisons are on the same punctured sphere, so no change of base variable identifies the representations.

Let $\pi_j$ project onto the $V_j$-type. From $P(\theta)Y=\sum_i A_i$ up to a polynomial, we obtain
\[
            P(\theta)(H_j-\pi_jY)=A_j-\pi_j A_j .
\]
The right side is a Laurent polynomial. The germ $\pi_jY$ is again single-valued and meromorphic at zero. Comparing Laurent coefficients outside the finite support of the right side and the integer roots of $P$ shows that $H_j-\pi_jY$ is a Laurent polynomial. Hence $H_j$ is algebraic.

Finally subtract all these nonempty terms from $Y$. The remaining Taylor series $Y_0$ is algebraic and $P(\theta)Y_0$ is rational. Its branch average $\overline Y_0$ is rational with the same image. Their difference is killed by $P(\theta)$ and is a Laurent polynomial at zero, since it is single-valued there. Thus $Y_0$ is rational. On a tail its coefficients are a sum of polynomial multiples of distinct exponentials. Comparing with the empty terms by exponential independence over $K$ forces each rational multiplier to be polynomial. The exponentials in this last comparison are distinct by the power test. This proves separation.\end{proof}

\subsection{The common scalar data case}\label{s16.3}
\begin{proof}[Completion of Theorem~\ref{mainH}] The two cases differ according to whether the endpoints of the binomial have identical signed data. \step{Purely geometric quotient.} Write $v=R_v B_w\alpha^n$, $u=R_u B_w\beta^n$. Balance and rational support are necessary by separation applied to the two endpoints of the product on one progression. Reject if either fails. Choose $R_*$ with
\[
                \ord_c R_*=\min(\ord_c R_v,\ord_c R_u)
                      \quad\text{at every finite }c .
\]
Then $\hg(f)=\hg(R_* B_w)$, identifying sequences with their series. For sufficiency both remaining quotients are polynomials. The sum of these polynomial exponentials can be absorbed into one algebraic factor by differentiation and scaling.

For necessity take the constant and highest powers of every $Q_i$. The two terms in a given factor have the same row. Thus both endpoint products meet the same pole allowances. Under restriction their canonical corrections acquire the same scalar change by \S\ref{s15.2}, so the minimum of their orders is the order for $R_* B_w$ restricted to that progression. The same rows therefore work there. The translation argument of \S\ref{s5.2} carries a successful residue to every residue, including for the pole condition by \eqref{e9}. Empty data merely require polynomial corrections. This proves necessity with no increase in cost. The test of \S\ref{s13.1} applies.

\subsection{Different signed data and termination}\label{s16.4}
Suppose $\Delta\ne0$. Separation gives finite grade for both endpoints on every residue of a common step, hence globally. Test this first. Normalize
\[
      v=\alpha^n R_v B_{v_0},\quad t=\beta^n B_{\Delta/g},\quad
                        u=v C t^g .
\]
Here $v_0$ denotes signed data, and $C$ is adjusted accordingly. Enumerate normalized polynomial splittings $\prod Q_i(T)=1+C(n)T^g$ over $\overline{\Q}(n)$, allowing constant factors one. This is a finite factorization problem for each length, unchanged over $\C(n)$ by absolute factorization. At step $m$ and residue $r$ use the same splitting with $n=mj+r$, substituting for $T$ the rational correction times the new canonical geometric term. These substitutions are field isomorphisms and invertible scalings of the indeterminate. Denote the resulting coefficients by $q_{i,l}(j)$, with $q_{i,0}=1$, and the restricted canonical correction of $v$ by $R$.

Choose rows $w_{i,0}$ summing to $v_0(mx)$. For every nonzero coefficient require
\[
                 w_{i,l}(x)=w_{i,0}(x)+l\,\Delta(mx)/g
                    \quad\text{admissible or empty}.
\]
The highest rows sum to the signed data of $u$ pulled back by $m$. Each endpoint array therefore obeys \S\ref{s3.1} with a common denominator $N$ of the two inputs. An empty endpoint system has only empty rows. A factor with both endpoints empty has degree zero and is absorbed as a polynomial exponential into any other factor. Thus length is at most $-v_0(0)-(v_0+\Delta)(0)$. All nonempty endpoint rows have the common boundary minuses. Both systems shorten to $m'=\gcd(m,M)$ with the same $D,M$ of \S\ref{s3.1}. The intermediate rows then shorten by their displayed formula.

\step{The simultaneous pole test.} At every $-c$ require
\[
            \ord_{-c}R\ \ge\
           \sum_i\max_{l:q_{i,l}\ne0}\{-b_{w_{i,l}}(c)-\ord_{-c} q_{i,l}\}.
\]
Indeed the unknown constant terms of the factors have rational corrections with product $R$ and the maxima are their required minimum orders by \eqref{e7}. Assign these orders separately and give any surplus to one factor. Only finitely many zeros and poles of the rational functions need inspection. Geometric multipliers and constants can be assigned freely subject to their product. This constructs algebraic factors by summation and proves sufficiency. The separation lemma proves necessity.

\step{Why all the maxima descend together.} Work first with a splitting and rows on the shorter step. Pass from index $n$ to $kj+a$, $0\le a<k$. For a signed row $w$ write $Q_w$ for the correction of \S\ref{s15.2}, normalized by grouping the Pochhammer factors. This definition works for any integral array, and $Q_{w+w'}=Q_w Q_{w'}$ up to a nonzero constant. Write $c'=kc-a$ and $d_w=\ord_{-c}Q_w$. The coefficient of power $l$ and the target correction on the longer step have orders
\[
 \begin{aligned}
 \ord_{-c}\widehat q_{i,l}
    &=\ord_{-c'}q_{i,l}+d_{w_{i,l}}-d_{w_{i,0}},\\
 \ord_{-c}\widehat R
    &=\ord_{-c'}R+\sum_i d_{w_{i,0}} .
 \end{aligned}
\]
Indeed the multiplier for the indeterminate is the correction for the signed increment of the row. Its $l$th power accounts for the difference in the first line. Nonzero constants and geometric factors do not affect these orders. By the restriction identity,
\[
 -b_{\widehat w_{i,l}}(c)-\ord_{-c}\widehat q_{i,l}
 =-b_{w_{i,l}}(c')-\ord_{-c'}q_{i,l}+d_{w_{i,0}} .
\]
The added term is independent of $l$. It passes through the maximum, and its sum over $i$ cancels the change on the left. The map $c\mapsto c'$ is bijective on finite locations, including nonrational ones with zero allowance.

Conversely, a long-step splitting pulls back from the shorter one by the inverse affine field isomorphism and inverse scaling of $T$. Each endpoint row descends by the period argument above. The intermediate rows descend with them since their increments pull back, and alternation descends by lifting units. Taking $a$ to be the discarded residue digit thus gives the same inequalities on the shorter step, even when the active powers attaining the maxima vary with the location.

Enumerate $m'\mid M$ and cover residues at least cost as in \S\ref{s15.3}. This completes Theorem~\ref{mainH}.\end{proof}

\section{Arbitrary rank under the projective hypothesis}\label{rank}
The hypothesis concerns the system. It need not be checked by the decision algorithm. Two tests for it are given in \cite[\S9]{hexagon:2612.06737v1}.

\begin{proof}
The moving-hyperplane argument in \cite[\S\S9.1--9.2]{hexagon:2612.06737v1} gives the factorization form of \S\ref{s13.3}. The observation is cyclic on every section and the state coordinates are independent. The scalar-twisted residual $y$ has simple shift space of rank $r$. Indeed a proper submodule gives a transported subspace of covectors, whose annihilator gives a periodic linear subspace.

The proof of \S\ref{s14.1}--\S\ref{s14.2} works verbatim with $r$ consecutive generators in each distant lattice. Simplicity is used only for the nonzero quotient and to exclude rationality. For the arc inequality, a recurrence of span $r$ gives a leading differential coefficient $z^D$ times a polynomial of degree at most $r$. The same indicial argument bounds the sum of ranks of the middle loop differences by $r$, replacing two by $r$ in \S\ref{s14.3}.

In \S\ref{s14.4} the determinant order becomes $d_{mx}-r w(x)$ while the minimum order remains $\nu_{mx}-w(x)$. Thus $1+h=-\nu_0=p_0$. An early first jump would contribute at least $r$ in the interior, in addition to at least one at the boundary. This violates the new arc inequality and gives exactly the same finite row bound. Use \S\ref{s15.1}--\S\ref{s15.3}, replacing two consecutive values by $r$ consecutive values to transport a filter. For clarity, each candidate produces a finite list of congruence classes in the original index. Lift these classes to their least common multiple and check coverage by a finite union. All classes in a passing cover have the same cost $1+h=p_0$. Any factorization requires at least that many factors by the count at zero, so a cover proves exact equality. Without a cover the grade is infinite. This proves Theorem~\ref{mainI}.\end{proof}

\step{What the integer class measures.} In this class of systems finite grade forces the integer forward pole to count \emph{all} algebraic factors of a shortest representation. This is an analogue of the height formula for order one. The inequality $p_x+q_x\le2$ is an inexpensive first rejection test. For the surviving systems the determinant bounds where the scalar rows can jump, while the Euler filter decides existence of the last algebraic factor.
\section{Open problems}\label{open}

\step{Descent.} For arbitrary reduced data, does every finite grade admit a witness at step one? Section~\ref{s3.7} identifies the first possible obstruction in terms of height and the dimension of a span. The example with 24 positions explains why simply retaining the first block need not work.

\step{Implementation.} Can the searches be made practical for order-two recurrences? The denominator and period bounds allow exhaustive enumeration, but they are designed to prove termination. The supplementary programs implement the finite catalogue and the projection checks. A general implementation must also perform the algebraicity tests and the search for a least-cost cover.

\bibliographystyle{plain}
\bibliography{references}
\end{document}